\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\D}{\Delta}

\title{Routing by Delayed Travel Times:\\ the Loss against the Dynamic System Optimum}
\hypersetup{pdftitle={Routing by Delayed Travel Times: the Loss against the Dynamic System Optimum},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Traffic enters a network at a constant rate, and every particle takes the route that was fastest a fixed time $\D$ earlier. We compare the mean travel time of this rule with the dynamic system optimum, in the model of flows over time with deterministic point queues. On $m$ parallel links with equal free-flow time $\tau$ and equal capacity, with an inflow equal to the total capacity, the optimum is $\tau$, and the excess of the delayed rule converges, as the horizon grows, to $(m-1)(m+2)\D/(2m)$. So the loss is $\D$ for two links and grows linearly with the number of links. If the $m=b^h$ routes form a $b$-ary hierarchy of depth $h$ in which every node has its own table over its outgoing edges, the limiting loss lies between $hb\D/2$ and $h(b-1)\D$. For a binary hierarchy it is exactly $\D\log_2m$. The same accounting, split by split, holds in series-parallel networks with arbitrary capacities at the splits. It is exact if every split has two outgoing edges, and the loss is then $\D$ times the average number of splits on a route. For two links of capacity $\nu$ and any inflow $u$ with $\nu<u\le2\nu$ the loss converges to $u(u-\nu)\D/(2\nu^2)$. For $m\ge3$ links and $\nu<u\le(m-1)\nu$ it converges to $(u-\nu)\D/(2\nu)$, whatever the number of links. Two consequences concern routes that are fixed at departure with current travel times, and traffic in which only a share of the drivers follows the delayed information. Arithmetic steps of the proofs are checked in Lean.
\end{abstract}

\section{Introduction}

Route guidance reacts to travel times that have been measured, transmitted and processed, so a driver acts on a state of the network that has passed. A driver who chooses a route at the start of a trip is in the same position: when the bottleneck is reached, the information is as old as the drive there. All drivers who decide at about the same time see the same outdated state and choose the same route. That route fills up, the others empty, and the next group reverses the choice.

We ask how much this costs in comparison with the best routing. The setting is the simplest in which the question has content. Particles enter at a constant rate, each link has a capacity and a deterministic point queue, and each particle joins the link whose travel time was smallest $\D$ time units earlier. The benchmark is the dynamic system optimum, the smallest mean travel time over all flows over time with the same inflow.

\paragraph{Background.}
Oscillations of shortest-path routing with delayed measurements in communication networks were studied in~\cite{bertsekas}, the value of old information for load balancing in~\cite{mitz}, and adaptive routing with stale information in~\cite{fischer}. A more recent line of work uses smooth choice rules, such as the multinomial logit rule, and asks when an equilibrium loses its stability. A road model with two routes, in which the travel time grows exponentially with the number of vehicles, is analysed in~\cite{krall}: beyond a critical delay a Hopf bifurcation leads to growing oscillations and congestion, and averaging the information over time or reducing the share of informed drivers can prevent this. Queues whose customers choose by delayed information are studied in~\cite{pender,doldo}. In~\cite{abe} the routing decision uses the current state but takes effect only after a delay; for two parallel infinite-server queues the linearized system has the same characteristic equation as the one with delayed information. The analyses in~\cite{krall,abe} locate the onset of oscillations and do not compare the travel times with a system optimum. To our knowledge, the gap between the delayed rule and the dynamic system optimum had not been determined in the point-queue model, and we know of no previous bound to compare with.

\paragraph{Results.}
Let $m_T$ be the mean travel time of the particles that enter during $[0,T]$, and $\OPT_T$ its minimum over all flows over time. The model and the routing rule are defined in Section~\ref{sec:model}. All networks are empty at time $0$.

\begin{theorem}[parallel links, full load]\label{thm:links}
Let $m\ge2$ parallel links have the same free-flow time $\tau\ge0$ and the same capacity $\nu>0$, let the inflow be $m\nu$, and let all particles follow one table with information delay $\D>0$. Then $\OPT_T=\tau$ for all $T>0$, and
\[
\lim_{T\to\infty}(m_T-\tau)\ =\ \frac{(m-1)(m+2)}{2m}\,\D\ =\ \Bigl(\frac{m+1}2-\frac1m\Bigr)\D .
\]
For every finite $T>0$ we have $m_T-\tau\le\frac{(m-1)(m+2)}{2m}\D\,\bigl(1+(m-1)(m+2)\D/(2T)\bigr)$.
\end{theorem}

For $\tau>0$ the ratio $m_T/\OPT_T$ tends to $1+(m-1)(m+2)\D/(2m\tau)$, which is unbounded in $m$ and in $\D/\tau$.

In the second setting the $m=b^h$ routes are organized as a complete $b$-ary tree with root $s$. An edge that leaves a node at depth $l$ has capacity $b^{h-l-1}\nu$, and the $b^h$ edges of the last level end at $t$. Every node has its own table, which compares only the queues of its own outgoing edges, $\D$ time units ago.

\begin{theorem}[hierarchy of local tables, full load]\label{thm:tree}
Let $b\ge2$, $h\ge1$ and $m=b^h$, let the inflow be $m\nu$, and let all routes have the same total free-flow time $\tau$. Then $\OPT_T=\tau$ and
\[
\frac{hb\D}2\ \le\ \liminf_{T\to\infty}(m_T-\tau)\ \le\ \limsup_{T\to\infty}(m_T-\tau)\ \le\ h(b-1)\D .
\]
In particular $\lim_{T\to\infty}(m_T-\tau)=h\D=\D\log_2m$ for $b=2$.
\end{theorem}

So local tables reduce the loss from linear in $m$ to logarithmic in $m$: with $m=2^h$ routes the binary hierarchy loses $\D\log_2m$ and a single table over $m$ parallel links more than $m\D/2$ if $m\ge3$, which is at least as much as soon as $h\ge2$. The number of routes and the total capacity are the same; the difference is that a wrong decision at a node moves only the traffic of that node.

Both theorems are cases of a statement on series-parallel networks. Section~\ref{sec:model} defines series-parallel networks of capacity $c$, in which the capacities that leave a node sum to the capacity that enters it. A \emph{split} is a node $v$ with $k_v\ge2$ outgoing edges. Let $c_v$ be the sum of their capacities, and $\nu_{v,1}\ge\dots\ge\nu_{v,k_v}$ these capacities in order. Put
\begin{equation}\label{eq:lambda}
\lambda_v=\begin{cases}c_v&\text{if }k_v=2,\\[2pt] \tfrac12k_vc_v&\text{if the edges that leave $v$ have equal capacities},\\[2pt] \sum_{i=1}^{k_v-1}i\,\nu_{v,i}&\text{otherwise.}\end{cases}
\end{equation}
The first two cases agree when both apply.

\begin{theorem}[series-parallel networks, full load]\label{thm:sp}
In a series-parallel network of capacity $c$ with inflow $c$, in which all routes have total free-flow time $\tau$ and every split $v$ has a local table with information delay $\D$, we have $\OPT_T=\tau$ and
\[
\sum_v\frac{\lambda_v}c\,\D\ \le\ \liminf_{T\to\infty}(m_T-\tau)\ \le\ \limsup_{T\to\infty}(m_T-\tau)\ \le\ \sum_v\frac{c_v}c\,(k_v-1)\D ,
\]
where the sums run over the splits. If every split has two outgoing edges, with any capacities, then $m_T-\tau$ converges to $\D\sum_vc_v/c$.
\end{theorem}

Here $c_v/c$ is the share of the traffic that passes $v$ if every edge carries its capacity, so $\sum_vc_v/c$ is the average number of splits on a route.

Below full load the limit is known exactly in two cases.

\begin{theorem}[two links, any load]\label{thm:two}
Let two parallel links have free-flow time $\tau$ and capacity $\nu$, and let the inflow be $u$ with $\nu<u\le2\nu$. Then $\OPT_T=\tau$,
\[
m_T-\tau\ \le\ \frac{u(u-\nu)}{2\nu^2}\,\D\quad\text{for all }T>0,\qquad\text{and}\qquad \lim_{T\to\infty}(m_T-\tau)=\frac{u(u-\nu)}{2\nu^2}\,\D .
\]
The inflow changes links at times whose distances converge to $u\D/\nu$.
\end{theorem}

\begin{theorem}[at least three links, partial load]\label{thm:partial}
Let $m\ge3$ parallel links have free-flow time $\tau$ and capacity $\nu$, and let the inflow be $u$ with $\nu<u\le(m-1)\nu$. Then $\OPT_T=\tau$, and
\[
m_T-\tau\ \le\ \frac{u-\nu}{2\nu}\,\D\quad\text{for all }T>0,
\]
with equality if $T$ is a multiple of $\D$. In particular $m_T-\tau$ converges to $(u-\nu)\D/(2\nu)$.
\end{theorem}

At $u=(m-1)\nu$ this loss is $(m-2)\D/2$, and at $u=m\nu$ it is $(m-1)(m+2)\D/(2m)$ by Theorem~\ref{thm:links}.

Theorem~\ref{thm:two} is stable under a small difference $\delta$ of the free-flow times: Proposition~\ref{prop:delta} gives the limit up to an error of at most $3\delta/2$, so the value of Theorem~\ref{thm:two} is also obtained by letting first $T\to\infty$ and then $\delta\to0$.

\begin{corollary}[routes fixed at departure]\label{cor:dep}
Let a common link with free-flow time $\tau_0>0$ and capacity at least $m\nu$ lead to the $m\ge2$ links of Theorem~\ref{thm:links}, let the inflow be $m\nu$, and let every particle fix its route when it departs, by the table rule with the current queues. Then $\OPT_T=\tau_0+\tau$ and
\[
\lim_{T\to\infty}\frac{m_T}{\OPT_T}\ =\ 1+\frac{(m-1)(m+2)}{2m}\cdot\frac{\tau_0}{\tau_0+\tau}.
\]
\end{corollary}

So exact and current travel times do not remove the loss if the decision precedes the bottleneck by $\tau_0$. If the same choice is made at the branch point, an equal division of the inflow keeps all travel times equal to $\tau_0+\tau$, and nothing is lost.

\begin{corollary}[share of reactive drivers]\label{cor:share}
In the setting of Theorem~\ref{thm:links} let a share $p\in(0,1]$ of the inflow follow the delayed table, and let the rest divide evenly over the $m$ links. Then $\OPT_T=\tau$ and
\[
\lim_{T\to\infty}(m_T-\tau)\ =\ p\,\frac{(m-1)(m+2)}{2m}\,\D .
\]
\end{corollary}

In the road model of~\cite{krall}, congestion caused by delayed information can be prevented if only a share of the drivers is informed. In the point-queue model the loss is proportional to this share.

\paragraph{Idea of the proofs.}
The bounds for networks at full load come from one statement on a single split (Proposition~\ref{prop:split}). The table changes only when the edge that receives the inflow has become as expensive as another one, so every choice is kept for at least $\D$. For the upper bound we record for each edge without inflow the time at which its queue would be empty. These \emph{expiry times} stay within a bounded distance of the smallest one, and the total queue can grow only while some edge is idle, which means while the smallest expiry time is past. For the lower bound, each edge has to wait until the other edges have had their turn, and the capacity that it wastes when it is empty turns into queue elsewhere. The expiry times also show that turns last at least $k\D/(k-1)$ on average for $k$ equal edges, which is what makes the two bounds meet at $k=2$. For equal parallel links and a constant inflow the expiry times satisfy an explicit recursion, and the exact limit follows from it. In a network the inflow of an inner node can fall below its capacity, but the total amount that is missing is finite, and the bounds for the split survive this.

\paragraph{Scope.}
The results hold for the rule that sends all particles arriving at the same time to one edge, as a best response does. Smooth rules such as those in~\cite{krall,abe,pender,doldo} behave differently. Theorems~\ref{thm:links}, \ref{thm:tree} and~\ref{thm:sp} concern an inflow equal to the capacity of the network. A local table compares only the queues of its own edges; tables that add travel times beyond the next node are not covered. The benchmark is $\OPT_T=\tau$ in all these settings, because they can carry the inflow without queues. The results do not bound the loss in other networks.

\section{Model}\label{sec:model}

\paragraph{Point queues.}
An edge $e$ has a free-flow time $\tau_e\ge0$, a capacity $\nu_e>0$ and a point queue at its entrance. All inflow rates are \emph{step functions}: right-continuous, piecewise constant with finitely many jumps in every bounded interval, and zero before time $0$. If $g$ is the inflow rate of $e$, its queue $q_e$ is continuous, $q_e=0$ up to time $0$, and its right derivative is
\[
q_e'=g-\nu_e\ \text{ if }q_e>0\text{ or }g>\nu_e,\qquad q_e'=0\ \text{ otherwise}.
\]
The queue releases flow at rate $o_e=\nu_e$ if $q_e>0$ and $o_e=\min(g,\nu_e)$ otherwise, and this flow reaches the end of $e$ after a further $\tau_e$. So $q_e$ is piecewise linear with finitely many pieces on bounded intervals, and $o_e$ is again a step function. The queue is first in, first out. A particle that enters $e$ at time $\theta$ waits for the \emph{queue time} $w_e(\theta)=q_e(\theta)/\nu_e$ and needs $\tau_e+w_e(\theta)$ in total. A queue time falls at most at rate $1$, and at rate exactly $1$ if the queue is not empty and there is no inflow.

\paragraph{The table rule.}
Let $v$ be a node with $k\ge2$ outgoing edges, numbered $1,\dots,k$, and with inflow $f$. We say that $e$ is \emph{strictly cheaper than $e'$ after $t$} if $w_e<w_{e'}$ on $(t,t+\eta)$ for some $\eta>0$. For piecewise linear functions this is the lexicographic comparison of the pairs (value at $t$, right derivative at $t$). The table $A(t)$ holds one edge. It is the edge $1$ for $t<0$. It keeps its edge until the first time $t$ at which some edge is strictly cheaper than it after $t$. Then it changes, at time $t$, to the edge with the smallest index among the edges for which no edge is strictly cheaper after $t$. The whole flow that reaches $v$ at time $\theta$ enters the edge
\[
C(\theta)=A(\theta-\D),
\]
where $\D>0$ is the \emph{information delay}. We say that $C(\theta)$ is \emph{fed} at time $\theta$ and that the other edges are unfed, also at times with $f(\theta)=0$.

The table compares queue times. If the edges have equal capacity this is a comparison of queues. In all our settings except Proposition~\ref{prop:delta}, the free-flow time from $v$ to the destination is the same over every outgoing edge. So the edge with the smallest queue time is the one with the smallest sum of its queue time and the free-flow time to the destination. Queues beyond the next node do not enter the table.

\begin{lemma}\label{lem:exist}
If $f$ is a step function, the rule defines $A$, $C$ and the queues uniquely for all times. $A$ and $C$ have finitely many changes in every bounded interval, and the outflows $o_e$ are step functions. At every time $t$ no edge is strictly cheaper than $A(t)$ after $t$; in particular $w_{A(t)}(t)\le w_e(t)$ for all $e$.
\end{lemma}
\begin{proof}
Suppose that $A$ is known before time $n\D$ and has finitely many changes in bounded intervals; this holds for $n=0$. Then $C$ is known on $[n\D,(n+1)\D)$, the inflow of every edge is a step function there, and the queues are determined and piecewise linear with finitely many pieces. Cut the interval into finitely many parts such that on each part all $w_e$ are linear and no two of them cross in the interior. On such a part the set of cheapest edges is constant in the interior, so $A$ changes only at the finitely many left end points. The set of times at which a given edge is not cheapest in the sense of the rule contains its infimum, because the comparison after $t$ concerns an interval to the right of $t$; so the first time in the rule exists. This determines $A$ on $[n\D,(n+1)\D)$. The last statement is the rule itself, and the inequality follows by continuity.
\end{proof}

With $f$ the inflow at a source of constant rate, parallel links are the case of one node. If a node is not the source, its inflow is the sum of the delayed outflows of the edges that enter it. In an acyclic network these are step functions by induction, so the flow is unique in the whole network.

\paragraph{Mean travel time and optimum.}
Particles enter the source at constant rate $u>0$ from time $0$ on. $m_T$ is the average over the particles that enter in $[0,T]$ of the time from entry to arrival at the destination $t$; all these particles are counted, also those that arrive after $T$. $\OPT_T$ is the infimum of this average over all flows over time with the same inflow, with arbitrary division of the flow at the nodes. If all routes have free-flow time $\tau$, then $\OPT_T\ge\tau$, with equality if some division creates no queue. The \emph{loss} is $m_T-\OPT_T$.

\begin{lemma}[waiting time]\label{lem:wait}
Let a finite acyclic network have the free-flow time $\tau$ on all routes, let $Q$ be the sum of all queues, and suppose that every particle has finished its last wait at most $K$ time units after its entry. Then for all $T>0$
\[
\int_0^TQ(\theta)\dd\theta\ \le\ uT\,(m_T-\tau)\ \le\ \int_0^{T+K}Q(\theta)\dd\theta .
\]
\end{lemma}
\begin{proof}
At time $\theta$ the mass of waiting particles is $Q(\theta)$. So $\int_0^{T'}Q$ is the total time spent waiting before $T'$, summed over all particles. Before $T$ only particles that entered in $[0,T]$ wait, and $uT(m_T-\tau)$ is the total waiting time of these particles, which gives the first inequality. They have finished waiting by time $T+K$, which gives the second.
\end{proof}

\paragraph{Series-parallel networks.}
A \emph{series-parallel network of capacity $c$} from $s$ to $t$ is
\begin{itemize}
\item a single edge of capacity $c$ from $s$ to $t$; or
\item a series composition of two such networks of capacity $c$, where the end of the first is the start of the second; or
\item a parallel composition of $k\ge2$ branches with capacities $c_1+\dots+c_k=c$, where branch $i$ is an edge of capacity $c_i$ from $s$, which either ends at $t$ or is followed by a series-parallel network of capacity $c_i$ that ends at $t$.
\end{itemize}
The free-flow times are arbitrary subject to the condition that every route from $s$ to $t$ has the same total $\tau$. A node with one outgoing edge sends all its inflow into this edge, and a split uses its table. All splits have the same delay $\D$. By induction over the composition,
\begin{equation}\label{eq:cap}
\begin{minipage}{0.86\textwidth}
the capacities of the edges that leave $s$ sum to $c$, those of the edges that enter $t$ sum to $c$, and at every other node $v$ the capacities of the entering edges and of the leaving edges have the same sum $c_v$.
\end{minipage}
\end{equation}
Indeed, in a series composition both sums at the joining node are $c$, and in a parallel composition the head of the first edge of branch $i$ has one entering edge, of capacity $c_i$, and leaving edges of total capacity $c_i$.

The $b$-ary hierarchy of Theorem~\ref{thm:tree} is the network obtained by nesting parallel compositions of $b$ branches of equal capacity $h$ times.

\begin{remark}[queues at the end of a link]\label{rem:exit}
The position of the queue determines what is observed. Consider parallel links with equal free-flow time $\tau$ whose queues are at the exits. A particle joins the queue $\tau$ time units after its entry, so the exit queue at time $\theta$ equals the entrance queue of our model at time $\theta-\tau$. A rule that reads the exit queues of $\D$ time units ago is therefore the rule above with delay $\D+\tau$, and the travel times are the same. Even a table of current exit queues has the effective delay $\tau$.
\end{remark}

\section{One split}\label{sec:split}

Let $v$ be a split with edges $1,\dots,k$, capacities $\nu_1,\dots,\nu_k$ in any order, and $F=\nu_1+\dots+\nu_k$. Its inflow is a step function $f$ with $0\le f\le F$. The \emph{deficit} of $f$ is $\int_0^\infty(F-f)$, and we write $R(s)=\int_s^\infty(F-f)$. Let $Q=\sum_eq_e$.

\begin{proposition}\label{prop:split}
\begin{enumerate}
\item[(a)] $Q(t)\le(k-1)F\D$ for all $t$.
\item[(b)] If the deficit of $f$ is finite, then $\liminf_{t\to\infty}Q(t)\ge\lambda\D$, where $\lambda=F$ if $k=2$, $\lambda=kF/2$ if all capacities are equal, and in all cases $\lambda=\sum_{i=1}^{k-1}i\,\nu_{(i)}$ for the capacities $\nu_{(1)}\ge\dots\ge\nu_{(k)}$ in order.
\item[(c)] If the deficit of $f$ is finite, then $\int_0^\infty(\nu_e-o_e)<\infty$ for every edge $e$.
\end{enumerate}
\end{proposition}

The proof takes the rest of this section. A \emph{holding} of $A$ or of $C$ is a maximal interval on which it is constant.

\begin{lemma}[holdings]\label{lem:hold}
Every holding of $A$, and every holding of $C$, lasts at least $\D$. If $A$ changes from $c$ to $d$ at time $s$, then $C=c$ on $[s,s+\D)$, $C$ changes from $c$ to $d$ at time $s+\D$, and $w_c(s)=w_d(s)\le w_e(s)$ for all $e$.
\end{lemma}
\begin{proof}
The first holding of $A$ contains all negative times. Let $A$ change from $c$ to $d$ at time $s\ge0$, and suppose that the holding of $c$ has lasted at least $\D$. Then $A=c$ on $[s-\D,s)$, so $C=c$ on $[s,s+\D)$. On this interval every $e\ne c$ is unfed, hence
\[
w_e(\theta)=\max(0,w_e(s)-(\theta-s))\ \ (e\ne c),\qquad w_c(\theta)\ge\max(0,w_c(s)-(\theta-s)).
\]
By Lemma~\ref{lem:exist}, $w_d(s)\le w_e(s)$ for all $e$. So $w_d(\theta)\le w_e(\theta)$ for all $e$ and all $\theta\in[s,s+\D)$, and no edge is strictly cheaper than $d$ after any of these times. Hence $A=d$ on $[s,s+\D)$, and the holding of $d$ lasts at least $\D$. By induction this holds for all holdings of $A$. Since $C(\theta)=A(\theta-\D)$, it holds for $C$. Finally, $w_c\le w_d$ before $s$ by Lemma~\ref{lem:exist}, so $w_c(s)\le w_d(s)$ by continuity.
\end{proof}

\paragraph{Expiry times.}
For an edge $e$ that is unfed at time $t\ge0$ let
\[
E_e=b+w_e(b),
\]
where $b$ is the end of the last holding of $C$ on $e$ before $t$, and $E_e=0$ if $e$ has not been fed yet. As long as $e$ is unfed, $E_e$ is constant and
\begin{equation}\label{eq:exp}
w_e(t)=\max(0,E_e-t).
\end{equation}
Let $M(t)$ be the minimum of $E_e$ over the edges that are unfed at time $t$.

\begin{lemma}[expiry times]\label{lem:expiry}
For all $t\ge0$ and every edge $e$ that is unfed at time $t$,
\[
E_e\ \le\ \max(t,M(t))+\frac F{\nu_e}\D .
\]
If $C$ changes from $c$ to $d$ at time $s+\D$, then the new expiry time $E_c$ and the last expiry time $E_d$ of $d$ satisfy
\begin{equation}\label{eq:gain}
\max(s,E_d)+\frac{F\D-\rho}{\nu_c}\ \le\ E_c\ \le\ \max(s,E_d)+\frac F{\nu_c}\D,\qquad E_c\ge E_d,\qquad \rho=\int_s^{s+\D}(F-f).
\end{equation}
\end{lemma}
\begin{proof}
We first show~\eqref{eq:gain}. By Lemma~\ref{lem:hold}, $A$ changes from $c$ to $d$ at time $s$, $c$ is fed during $[s,s+\D)$, and $d$ is unfed at time $s$ with $w_c(s)=w_d(s)=\max(0,E_d-s)$. So $s+w_c(s)=\max(s,E_d)$. During $[s,s+\D)$ the right derivative of $w_c$ is $f/\nu_c-1$ or, if the queue is empty and $f\le\nu_c$, it is $0$. Hence it is at least $f/\nu_c-1$, at least $-1$, and at most $F/\nu_c-1$. Integration gives
\[
w_c(s)+\frac{F\D-\rho}{\nu_c}-\D\ \le\ w_c(s+\D)\ \le\ w_c(s)+\frac{F}{\nu_c}\D-\D,\qquad w_c(s+\D)\ge w_c(s)-\D,
\]
and $E_c=s+\D+w_c(s+\D)$ gives~\eqref{eq:gain}.

The first claim is proved by induction over the changes of $C$. At time $0$ all expiry times are $0$. Between two changes the expiry times and $M$ are constant and the right side does not decrease in $t$. Let $C$ change from $c$ to $d$ at time $s+\D$, let $U$ be the set of unfed edges before the change and $U'=(U\setminus\{d\})\cup\{c\}$ the set after it, with minima $M$ and $M'$. The set $U$ is the same during $[s,s+\D)$. Since $E_c\ge E_d\ge M$, we have $M'\ge M$, so the claim remains true for the edges of $U\setminus\{d\}$. For $c$ we have to show
\[
\max(s,E_d)\le\max(s+\D,M').
\]
This is clear if $E_d\le s+\D$. Otherwise $w_d(s)=E_d-s>0$. Every $e\in U$ has $w_e(s)\ge w_d(s)>0$ and hence $E_e=s+w_e(s)\ge E_d$. Together with $E_c\ge E_d$ this gives $M'\ge E_d$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:split}(a)]
The right derivative of $Q$ is
\begin{equation}\label{eq:dQ}
Q'=f-\sum_eo_e=-(F-f)+\sum_e(\nu_e-o_e).
\end{equation}
Suppose that at time $t$ all unfed edges have a positive queue. Then only the term of the fed edge $C=C(t)$ can be different from $0$ in the last sum. It is $0$ if $q_C>0$ or $f\ge\nu_C$, and otherwise it is $\nu_C-f\le F-f$. So $Q'(t)\le0$. In other words, $Q$ can grow at time $t$ only if some unfed edge $j$ is empty at time $t$.

Let $t$ be such a time. Then $E_j\le t$, so $M(t)\le t$, and by Lemma~\ref{lem:expiry} and~\eqref{eq:exp} every unfed edge $e$ has $q_e(t)=\nu_e\max(0,E_e-t)\le F\D$. The fed edge is $C=A(t-\D)$, so $w_C(t-\D)\le w_j(t-\D)$. A queue time falls at most at rate $1$, so $w_j(t-\D)\le w_j(t)+\D=\D$. The queue of $C$ grows at most at rate $F-\nu_C$, and therefore
\[
q_C(t)\ \le\ \nu_C\D+(F-\nu_C)\D=F\D .
\]
(For $t<\D$ the queues at time $t-\D$ are $0$ and the bound holds as well.) Since $q_j(t)=0$, at most $k-1$ edges have a queue, and $Q(t)\le(k-1)F\D$.

So $Q\le(k-1)F\D$ at all times at which $Q'>0$. If $Q(t_1)>(k-1)F\D$ for some $t_1$, then, since $Q(0)=0$ and $Q$ is continuous and piecewise linear, there is a time $t<t_1$ with $Q(t)>(k-1)F\D$ and $Q'(t)>0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:split}(c)]
Integrating~\eqref{eq:dQ} over $[0,t]$ gives $\sum_e\int_0^t(\nu_e-o_e)=Q(t)+\int_0^t(F-f)\le(k-1)F\D+R(0)$. All terms on the left are non-negative and non-decreasing in $t$.
\end{proof}

\paragraph{Lower bound.}
Let the deficit be finite, so that $R(s)\to0$ as $s\to\infty$. An edge that is empty and unfed has $o_e=0$. By~\eqref{eq:dQ}, for $s\le t$,
\begin{equation}\label{eq:idle}
Q(t)\ \ge\ Q(s)-R(s)+\sum_j\nu_j\,\bigl|\{\theta\in[s,t]:j\text{ is unfed and empty at }\theta\}\bigr| .
\end{equation}
Every edge is fed at arbitrarily late times: an edge that is unfed from some time on is empty from some time on, and then the right side of~\eqref{eq:idle} tends to infinity, against part~(a). So $C$ changes infinitely often. Let $0=S_0<S_1<S_2<\dots$ be the starting times of the holdings of $C$ in $[0,\infty)$ and $c_n$ the edge held on $[S_n,S_{n+1})$. By Lemma~\ref{lem:hold}, $S_{n+1}-S_n\ge\D$; for $n=0$ this holds since $C(\theta)=A(\theta-\D)=1$ for $\theta<\D$.

For $n\ge0$ and $j\ne c_n$ let $b_j^n$ be the first time after $S_n$ at which $j$ is fed, and put
\[
G_n=\sum_{j\ne c_n}\nu_j\,(b_j^n-S_n).
\]

\begin{lemma}[deadlines]\label{lem:dead}
$\displaystyle\liminf_{t\to\infty}Q(t)\ge\limsup_{n\to\infty}G_n$.
\end{lemma}
\begin{proof}
Fix $n$. Edge $j\ne c_n$ is unfed during $[S_n,b_j^n)$, and it is empty there except for a time of at most $w_j(S_n)$. So for $t\ge\max_jb^n_j$, \eqref{eq:idle} with $s=S_n$ gives
\[
Q(t)\ \ge\ \sum_{j\ne c_n}\Bigl(q_j(S_n)+\nu_j\max\bigl(0,b_j^n-S_n-w_j(S_n)\bigr)\Bigr)-R(S_n)\ \ge\ G_n-R(S_n).
\]
Hence $\liminf_tQ(t)\ge G_n-R(S_n)$ for every $n$, and $R(S_n)\to0$.
\end{proof}

\begin{lemma}[number of holdings]\label{lem:count}
There is a constant $K_0$ such that for all $N\ge1$
\[
\sum_{n=0}^{N-1}\frac{F\D}{\nu_{c_n}}\ \le\ (k-1)\,S_N+K_0 .
\]
\end{lemma}
\begin{proof}
Let $\Phi(t)$ be the sum of the expiry times of the $k-1$ edges that are unfed at time $t$. It is constant between changes of $C$ and starts with the value $0$. At time $S_{n+1}$ the edge $c_{n+1}$ leaves the set of unfed edges and $c_n$ joins it, and by~\eqref{eq:gain} $\Phi$ grows by at least $(F\D-\rho_n)/\nu_{c_n}$, where $\rho_n=\int_{S_{n+1}-\D}^{S_{n+1}}(F-f)$. The intervals $[S_{n+1}-\D,S_{n+1}]$ do not overlap, so $\sum_n\rho_n\le R(0)$. Hence
\[
\Phi(S_N)\ \ge\ \sum_{n=0}^{N-1}\frac{F\D}{\nu_{c_n}}-\frac{R(0)}{\min_e\nu_e}.
\]
On the other hand $E_e\le t+w_e(t)$ for an unfed edge by~\eqref{eq:exp}, and $w_e(t)\le(k-1)F\D/\nu_e$ by part~(a). So $\Phi(S_N)\le(k-1)S_N+\sum_e(k-1)F\D/\nu_e$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:split}(b)]
Write $G^*=\limsup_nG_n$. It is finite by Lemma~\ref{lem:dead} and part~(a), and we show $G^*\ge\lambda\D$ in each case. The times $b_j^n$, $j\ne c_n$, are starting times of different holdings after $S_n$. So the $i$-th smallest of them is at least $S_{n+i}$, and
\begin{equation}\label{eq:ith}
S_{n+i}\ \ge\ S_n+i\D .
\end{equation}

\emph{Any capacities.} Let $c$ be an edge of smallest capacity. It is fed at arbitrarily late times, so $c_n=c$ for infinitely many $n$. For such $n$, $G_n$ is a sum over the $k-1$ other edges, whose capacities are $\nu_{(1)}\ge\dots\ge\nu_{(k-1)}$. By~\eqref{eq:ith} the factors $b_j^n-S_n$ are at least $\D,2\D,\dots,(k-1)\D$ in some assignment. By the rearrangement inequality the sum is smallest if the largest capacity gets the smallest factor, so $G_n\ge\D\sum_{i=1}^{k-1}i\,\nu_{(i)}$.

\emph{Equal capacities.} Let $\nu_e=\nu=F/k$ for all $e$. Then $G_n\ge\nu\sum_{i=1}^{k-1}(S_{n+i}-S_n)$. For fixed $i$,
\[
\sum_{n=1}^N(S_{n+i}-S_n)=\sum_{n=N+1}^{N+i}S_n-\sum_{n=1}^{i}S_n\ \ge\ i\,S_N-\sum_{n=1}^iS_n .
\]
Lemma~\ref{lem:count} reads $Nk\D\le(k-1)S_N+K_0$, so $\liminf_NS_N/N\ge k\D/(k-1)$. The limsup of a sequence is at least that of its averages, hence
\[
G^*\ \ge\ \limsup_{N\to\infty}\frac1N\sum_{n=1}^NG_n\ \ge\ \nu\sum_{i=1}^{k-1}i\cdot\frac{k\D}{k-1}=\frac{k^2\nu\D}2=\frac{kF\D}2 .
\]

\emph{Two edges.} Now $c_n$ alternates, and $G_n=\nu_{c_{n+1}}(S_{n+1}-S_n)$. Let $\eta>0$. For all large $n$ we have $S_{n+1}-S_n\le(G^*+\eta)/\nu_{c_{n+1}}$. Inserting the sum of these inequalities into Lemma~\ref{lem:count} with $k=2$ gives, with a constant $K_1$,
\[
F\D\sum_{n=0}^{N-1}\frac1{\nu_{c_n}}\ \le\ (G^*+\eta)\sum_{n=0}^{N-1}\frac1{\nu_{c_{n+1}}}+K_1 .
\]
The two sums differ by at most $1/\min(\nu_1,\nu_2)$ and tend to infinity with $N$. So $F\D\le G^*+\eta$ for every $\eta>0$.
\end{proof}

\section{Networks at full load}

\begin{proof}[Proof of Theorem~\ref{thm:sp}]
\emph{Optimum.} By~\eqref{eq:cap} the flow that enters a node at the rate $c_v$ can be divided such that every leaving edge receives exactly its capacity. In this way every edge receives at most its capacity at all times, no queue forms, and $\OPT_T=\tau$.

\emph{Inflow of the nodes.} An edge releases at most its capacity. So by~\eqref{eq:cap} the inflow $f_v$ of an inner node $v$ satisfies $f_v\le c_v$, and the inflow of $s$ is $c$. An edge that leaves a node with only one outgoing edge has capacity $c_v$, hence never has a queue. Queues exist only on the edges that leave a split, and Proposition~\ref{prop:split} applies to each split $v$ with $F=c_v$ as far as $f_v$ has a finite deficit.

\emph{Deficits.} We show by induction in topological order that $\int_0^\infty(c_v-f_v)<\infty$ for every node $v\ne t$. At $s$ this integral is $0$. At another node $v$, the inflow is the sum of the outflows $o_e(\theta-\tau_e)$ of the entering edges $e$, where $o_e=0$ at negative times, so by~\eqref{eq:cap}
\[
\int_0^\infty(c_v-f_v)=\sum_{e\text{ enters }v}\Bigl(\nu_e\tau_e+\int_0^\infty(\nu_e-o_e)\Bigr).
\]
If $e$ leaves a node $v'$ with one outgoing edge, then $o_e=f_{v'}$ and $\nu_e=c_{v'}$, and the last integral is the deficit at $v'$. If $e$ leaves a split, it is finite by Proposition~\ref{prop:split}(c).

\emph{Losses.} Let $Q_v$ be the total queue on the edges that leave the split $v$, and $Q=\sum_vQ_v$. By Proposition~\ref{prop:split}, $Q_v\le(k_v-1)c_v\D$ at all times and $\liminf_tQ_v\ge\lambda_v\D$. All queue times are bounded, so Lemma~\ref{lem:wait} applies with some finite $K$ and $u=c$, and
\[
\frac1{cT}\int_0^TQ\ \le\ m_T-\tau\ \le\ \frac1{cT}\int_0^{T+K}Q\ \le\ \Bigl(1+\frac KT\Bigr)\sum_v\frac{c_v}c(k_v-1)\D .
\]
For $T\to\infty$ the lower limit of the left side is at least $\liminf_tQ(t)/c\ge\sum_v\lambda_v\D/c$. If $k_v=2$ for all $v$, then $\lambda_v=c_v=(k_v-1)c_v$ and both bounds agree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree}]
Apply Theorem~\ref{thm:sp} with $c=m\nu$. All splits have $b$ edges of equal capacity, so $\lambda_v=bc_v/2$. The $b^l$ nodes at depth $l$ have $c_v=b^{h-l}\nu$, so their shares $c_v/c$ sum to $1$, for each of the $h$ levels $l=0,\dots,h-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:links}]
This is the case of one split with $k=m$ and $F=c=m\nu$, and $\OPT_T=\tau$ follows from Theorem~\ref{thm:sp}. Here $f=F$, and the fed link has inflow $m\nu>\nu$ and releases flow at rate $\nu$. So~\eqref{eq:dQ} gives $Q'=\nu$ times the number of empty unfed links, and $Q$ never decreases. By Lemma~\ref{lem:turns} below, it converges to $Q_\infty=\frac12(m-1)(m+2)\nu\D$, so $Q\le Q_\infty$ at all times. A particle waits at most $\max_eq_e/\nu\le Q_\infty/\nu$, so Lemma~\ref{lem:wait} holds with $K=Q_\infty/\nu$. Dividing by $uT=m\nu T$ we obtain that $m_T-\tau$ converges to $Q_\infty/(m\nu)$, and that it is at most $Q_\infty(T+K)/(m\nu T)$, which is the bound for finite $T$.
\end{proof}

\begin{lemma}[turns on equal links]\label{lem:turns}
In the setting of Theorem~\ref{thm:links} the total queue satisfies $\lim_{t\to\infty}Q(t)=\frac12(m-1)(m+2)\nu\D$.
\end{lemma}
\begin{proof}
We measure time in units of $\D$ and queues in units of $\nu\D$, so $\nu=\D=1$. A fed queue grows at rate $m-1$, and an unfed queue falls at rate $1$ while it is positive. Call the $n$-th holding of $C$, $n\ge1$, the $n$-th \emph{turn}, and let $S_n$ be its start, with $S_1=0$. Let $e_n$ be the expiry time of the link of turn $n$ just before this turn, and $e_n=0$ if it has not been fed before.

\emph{The first turns.} Link 1 is fed from time $0$, and the other links are empty. A link whose turn is $n\le m-1$ has the queue $m-1$ at the end of this turn if the turn has length $1$, and then it is not empty before time $n+m-1\ge m$. So at each of the times $0,1,\dots,m-2$ there is an unfed empty link that has not been fed yet, no other unfed link is empty, and the fed link starts to grow. Hence $A$ changes at each of these times to such a link. So the first $m$ turns use all $m$ links, and
\begin{equation}\label{eq:init}
S_n=n-1\ \ (1\le n\le m),\qquad e_n=0\ \ (1\le n\le m),\qquad e_{m+j}=m+j-1\ \ (1\le j\le m-1),
\end{equation}
where the links are used for the second time in the order of their expiry times, as we show now.

\emph{The recursion.} Let $n\ge m$. Suppose that at time $S_n$ the expiry times of the $m-1$ unfed links are $e_{n+1}<\dots<e_{n+m-1}$ and that $e_{n+1}\ge\max(S_n,e_n)$. The link of turn $n$ has the queue $\max(0,e_n-S_n)$ at time $S_n$ and grows from then on, and the cheapest of the other links is the one that expires at $e_{n+1}$. Their queues are equal at the time $s_n$ with $\max(0,e_n-S_n)+(m-1)(s_n-S_n)=e_{n+1}-s_n$, that is,
\begin{equation}\label{eq:turn}
s_n=S_n+\frac{e_{n+1}-\max(S_n,e_n)}m,\qquad S_{n+1}=s_n+1 .
\end{equation}
Here $S_n\le s_n\le e_{n+1}$, and $A$ changes at $s_n$ to this link. At time $S_{n+1}$ the link of turn $n$ has the queue $e_{n+1}-s_n+m-1$, so its new expiry time is
\begin{equation}\label{eq:enew}
e_{n+m}=e_{n+1}+m .
\end{equation}
For $n=m$ the supposition holds by~\eqref{eq:init}, and~\eqref{eq:turn} and~\eqref{eq:enew} give $S_{m+1}=m+\frac1m$ and $e_{2m}=2m$. So $e_{m+1},\dots,e_{2m}$ are $m,m+1,\dots,2m-2,2m$. Therefore, as long as~\eqref{eq:enew} applies, $e_{n+m-1}=e_n+m$ for $n\ge m+1$, and the gaps $g_n=e_{n+1}-e_n$ with $n\ge m+1$ are $1$, except that $g_n=2$ if $n-1$ is a multiple of $m-1$. In particular the expiry times increase strictly, and the new one is the largest.

\emph{The lag.} Put $\delta_n=S_n-e_n$ for $n\ge m+1$, so $\delta_{m+1}=\frac1m$. Then~\eqref{eq:turn} reads
\begin{equation}\label{eq:lag}
\delta_{n+1}=\delta_n+1-g_n+\frac{g_n-\max(\delta_n,0)}m .
\end{equation}
The right side is non-decreasing in $\delta_n$. If $\delta_n<1$, then $\delta_{n+1}<1$ for $g_n=1$ and $\delta_{n+1}<\frac1m$ for $g_n=2$. So $\delta_n<1\le g_n$ for all $n\ge m+1$, which means $e_{n+1}>S_n$. This confirms the supposition for every $n$, and by induction~\eqref{eq:turn} to~\eqref{eq:lag} hold for all $n\ge m+1$.

\emph{Convergence.} Let $n_i=m+i(m-1)$ for $i\ge1$; these are the indices $n\ge m+1$ with $g_n=2$. Let $D_i=\delta_{n_i}$. By~\eqref{eq:lag}, and since $\max(\delta,0)\ge\delta$,
\[
\delta_{n_i+1}=-\frac{m-2}m+D_i-\frac{\max(D_i,0)}m .
\]
In each of the following $m-2$ steps $\delta$ increases by $(1-\max(\delta,0))/m\le\frac1m$. Hence $D_{i+1}\le(1-\frac1m)D_i$ if $D_i\ge0$. Moreover $D_{i+1}\ge0$ in this case, because a start at $-\frac{m-2}m$ leads to $0$ exactly and the steps are non-decreasing in $\delta$. The steps before $n_1$ start with $\delta_{m+1}=\frac1m$ and have $g=1$, so $D_1>0$. Therefore $0\le D_i\le(1-\frac1m)^{i-1}D_1\to0$.

\emph{The total queue.} At time $S_{n_i}$ the fed link is empty, since $D_i\ge0$, and the other links have the queues $e_{n_i+j}-S_{n_i}$ with $1\le j\le m-1$. The first gap after $n_i$ is $2$ and the next $m-2$ gaps are $1$, so $e_{n_i+j}-S_{n_i}=j+1-D_i$, and
\[
Q(S_{n_i})=\sum_{j=1}^{m-1}(j+1)-(m-1)D_i\ \longrightarrow\ \frac{(m-1)(m+2)}2 .
\]
As $Q$ never decreases, it converges to the same value.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dep}]
The common link never has a queue. A particle that departs at time $\theta$ reaches the branch point at $\theta+\tau_0$ and enters the link $A(\theta)$, where $A$ is the table that compares the queues at the branch point. So the flow that reaches the branch point at time $\theta'$ enters $A(\theta'-\tau_0)$, which is the table rule with delay $\tau_0$. The inflow of the branch point is $m\nu$ from time $\tau_0$ on. During $[0,\tau_0)$ all queues are empty and the table holds link $1$. After a shift of time by $\tau_0$ this is the setting of Theorem~\ref{thm:links} with $\D=\tau_0$. All routes share the first link, so the excess of $m_T$ over $\tau_0+\tau$ is the mean waiting time at the branch point, which converges to $(m-1)(m+2)\tau_0/(2m)$. The rate $\nu$ on every link creates no queue, hence $\OPT_T=\tau_0+\tau$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:share}]
The fed link receives the rate $(1-p)\nu+pm\nu$, so its queue grows at rate $p(m-1)\nu$. Every other link receives $(1-p)\nu<\nu$, so its queue falls at rate $p\nu$ while it is positive and stays empty otherwise. These are the rates of Theorem~\ref{thm:links} for links of capacity $p\nu$ and inflow $mp\nu$. The table depends only on the order of the queues and of their derivatives, so the queues are the same functions of time as in that setting. If all capacities and the inflow are multiplied by $p$, all queues are multiplied by $p$ and the table does not change. So the queues are $p$ times those for $p=1$, and the total queue converges to $\frac p2(m-1)(m+2)\nu\D$ by Lemma~\ref{lem:turns}. Lemma~\ref{lem:wait} holds with the actual inflow $u=m\nu$, and division by $m\nu$ gives the limit. An equal division of the whole inflow creates no queue, so $\OPT_T=\tau$.
\end{proof}

\section{Exact values below full load}

Throughout this section $a=u-\nu>0$. The rate $u/m\le\nu$ on each of the $m$ links creates no queue, so $\OPT_T=\tau$ in Theorems~\ref{thm:two} and~\ref{thm:partial}. Lemma~\ref{lem:hold} did not use the value of the inflow beyond $f\ge0$, so every holding lasts at least $\D$ here as well. Figure~\ref{fig:cycle} shows the queues on two links.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.66cm,y=1.45cm,font=\small,
  one/.style={blue!65!black,line width=1.1pt},two/.style={orange!85!black,line width=1.1pt,dashed}]
\begin{scope}
\draw[->] (0,0)--(10.4,0) node[below] {$\theta/\D$};
\draw[->] (0,0)--(0,2.25) node[right] {$q_e/(\nu\D)$};
\foreach \x in {2,4,6,8} \draw (\x,0.05)--(\x,-0.05) node[below] {\x};
\foreach \y in {1,2} \draw (0.08,\y)--(-0.08,\y) node[left] {\y};
\draw[one] (0,0)--(1,1)--(2,0)--(2.5,0)--(4.25,1.75)--(6,0)--(6.125,0)--(8.0625,1.9375)--(10,0);
\draw[two] (0,0)--(1,0)--(2.5,1.5)--(4,0)--(4.25,0)--(6.125,1.875)--(8,0)--(8.0625,0)--(10,1.9375);
\fill[blue!65!black] (0,-0.55) rectangle (1,-0.45) (2.5,-0.55) rectangle (4.25,-0.45) (6.125,-0.55) rectangle (8.0625,-0.45);
\fill[orange!85!black] (1,-0.72) rectangle (2.5,-0.62) (4.25,-0.72) rectangle (6.125,-0.62) (8.0625,-0.72) rectangle (10,-0.62);
\node[left] at (0,-0.585) {fed};
\node at (5,2.6) {\textbf{a}\quad $u=2\nu$, from the empty network};
\end{scope}
\begin{scope}[xshift=8.2cm]
\draw[->] (0,0)--(10.4,0) node[below] {$\theta/\D$};
\draw[->] (0,0)--(0,2.25) node[right] {$q_e/(\nu\D)$};
\foreach \x in {2,4,6,8} \draw (\x,0.05)--(\x,-0.05) node[below] {\x};
\foreach \y in {1,2} \draw (0.08,\y)--(-0.08,\y) node[left] {\y};
\draw[one] (0,0)--(1.5,0.75)--(2.25,0)--(3,0)--(4.5,0.75)--(5.25,0)--(6,0)--(7.5,0.75)--(8.25,0)--(9,0)--(10,0.5);
\draw[two] (0,0.75)--(0.75,0)--(1.5,0)--(3,0.75)--(3.75,0)--(4.5,0)--(6,0.75)--(6.75,0)--(7.5,0)--(9,0.75)--(9.75,0)--(10,0);
\fill[blue!65!black] (0,-0.55) rectangle (1.5,-0.45) (3,-0.55) rectangle (4.5,-0.45) (6,-0.55) rectangle (7.5,-0.45) (9,-0.55) rectangle (10,-0.45);
\fill[orange!85!black] (1.5,-0.72) rectangle (3,-0.62) (4.5,-0.72) rectangle (6,-0.62) (7.5,-0.72) rectangle (9,-0.62);
\node at (5,2.6) {\textbf{b}\quad $u=\tfrac32\nu$, limit cycle};
\draw[<->] (3,1.0)--(4.5,1.0) node[midway,above] {$u\D/\nu$};
\end{scope}
\end{tikzpicture}
\caption{Queues of link 1 (solid) and link 2 (dashed) under the delayed rule on two links. The bars below the axis show which link is fed. Each link is empty when its turn begins. The choice of the table changes where the two curves cross, and the inflow follows $\D$ later. The lengths of the turns are $\D$, $\tfrac32\D$, $\tfrac74\D,\dots$ in panel~\textbf{a} and tend to $2\D$; in panel~\textbf{b} they are $\tfrac32\D$.}
\label{fig:cycle}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Let $S_n$ and $c_n$ be the starting times and links of the holdings of $C$, as before, $h_n=S_{n+1}-S_n$ and $H=u\D/\nu$. We show by induction that
\begin{equation}\label{eq:rec}
h_0=\D,\qquad h_n=\D+\frac au\,h_{n-1}\quad(n\ge1),
\end{equation}
that $c_n$ is empty at time $S_n$, and that the other link has the queue $ah_{n-1}$ at time $S_n$, for $n\ge1$. Since $\D/(1-a/u)=u\D/\nu=H$, the recursion gives $h_n=H-(H-\D)(a/u)^n$, so $h_n<H$ and $h_n\to H$.

At time $0$ link 1 is fed and its queue starts to grow at rate $a$, while link 2 stays empty. So $A$ changes to link 2 at time $0$ and $C$ at time $\D$. Hence $h_0=\D$, and at time $S_1=\D$ link 2 is empty and link 1 has the queue $a\D$.

Let $n\ge1$ and let the statement on the queues hold at time $S_n$. The table changed to $c_n$ at time $S_n-\D$ and still holds it at time $S_n$, when $c_n$ has the strictly smaller queue. From $S_n$ on the queue of $c_n$ grows at rate $a$ and the other queue falls at rate $\nu$, so they meet after the time $r=ah_{n-1}/(a+\nu)=ah_{n-1}/u$ at the height $ar>0$. Then the other link is strictly cheaper after this time, and $A$ changes at $S_n+r$. So $h_n=r+\D$, which is~\eqref{eq:rec}. The link $c_n$ has been fed for the time $h_n$ and has the queue $ah_n$ at time $S_{n+1}$. The other link needs the further time $ar/\nu$ to become empty, and
\[
\frac{ar}\nu=\frac{a^2h_{n-1}}{u\nu}\le\frac{a^2H}{u\nu}=\frac{a^2}{\nu^2}\D\le\D
\]
since $a\le\nu$. So it is empty at time $S_{n+1}$, when its turn begins. This completes the induction.

A particle that enters at time $S_n+x$ with $0\le x<h_n$ finds the queue $ax$ and waits $ax/\nu$. The mean waiting time over the part $[S_n,S_n+y]$ of a holding is $ay/(2\nu)$, which is at most $aH/(2\nu)=u(u-\nu)\D/(2\nu^2)$. This gives the bound for all $T$. Over the holding $n$ the mean is $ah_n/(2\nu)$, which converges to this value, and the holding that contains $T$ has bounded length. So $m_T-\tau$ converges to it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:partial}]
We show by induction on $n\ge0$ that there are links $C_0,C_1,\dots$ such that $C=C_n$ on $[n\D,(n+1)\D)$, $C_n$ is empty at time $n\D$, and $A$ changes at time $n\D$ to a link $C_{n+1}\ne C_n$ that is empty at this time.

For $n=0$ we have $C_0=1$. Its queue starts to grow at time $0$ at rate $a>0$ and the other links stay empty, so $A$ changes at time $0$ to one of them.

Suppose that the statement holds up to $n$. On $[n\D,(n+1)\D)$ the link $C_{n+1}$ is unfed and empty, so no link is strictly cheaper after any of these times, and $A=C_{n+1}$ on the whole interval. Therefore $C=C_{n+1}$ on $[(n+1)\D,(n+2)\D)$, and $C_{n+1}$ is empty at time $(n+1)\D$. At this time its queue starts to grow. A link whose turn was the holding $i\le n$ had the queue $a\D$ at the end $(i+1)\D$ of this holding, and is empty after the further time $a\D/\nu\le(m-2)\D$, where we used $u\le(m-1)\nu$. So at time $(n+1)\D$ it can have a queue only if $n+1<i+1+(m-2)$, which leaves the $m-2$ values $i=n-m+3,\dots,n$. Together with $C_{n+1}$ these are at most $m-1$ links. So some other link is empty and unfed at time $(n+1)\D$, and it is strictly cheaper than $C_{n+1}$ after this time. Hence $A$ changes at $(n+1)\D$, to an empty link different from $C_{n+1}$.

A particle that enters at time $n\D+x$ with $0\le x<\D$ waits $ax/\nu$. The mean over a whole holding is $a\D/(2\nu)$, and over an initial part of a holding it is smaller. This proves the theorem.
\end{proof}

\paragraph{Different free-flow times.}
Let now two links have capacity $\nu$ and free-flow times $\tau$ and $\tau+\delta$ with $\delta>0$. The travel times are $\tau+q_1/\nu$ and $\tau+\delta+q_2/\nu$; let $g=(q_1-q_2)/\nu-\delta$ be their difference. Flow that enters at time $\theta$ takes link 1 if $g(\theta-\D)<0$ and link 2 if $g(\theta-\D)>0$. The network is empty before time $0$, so $g=-\delta$ there. The proof shows that $g$ has isolated zeros, so the rule does not have to say what happens at a tie. Here $\tau\le\OPT_T\le\tau+\delta$, since the rates $\nu$ on link 1 and $u-\nu\le\nu$ on link 2 create no queue.

\begin{proposition}\label{prop:delta}
Let $\nu<u\le2\nu$ and $0<\delta\le(u-\nu)^2\D/\nu^2$. Then
\[
-\frac\delta2\ \le\ \liminf_{T\to\infty}\Bigl(m_T-\tau-\frac{u(u-\nu)}{2\nu^2}\D\Bigr)\ \le\ \limsup_{T\to\infty}\Bigl(m_T-\tau-\frac{u(u-\nu)}{2\nu^2}\D\Bigr)\ \le\ \frac{3\delta}2 .
\]
\end{proposition}

So for $\tau>0$, if first $T\to\infty$ and then $\delta\to0$, the lower and the upper limit of $m_T/\OPT_T$ both tend to $1+u(u-\nu)\D/(2\nu^2\tau)$.

\begin{proof}
While link 1 is fed, $q_1$ grows at rate $a$ and $q_2$ does not grow, so $g$ increases at least at rate $a/\nu$. While link 2 is fed, $g$ decreases at least at rate $a/\nu$, since $q_2$ grows at rate $a$ and $q_1$ does not grow. At first link 1 is fed, and $g$ has its first zero at $t_1=\nu\delta/a$, with $q_1=\nu\delta$ and $q_2=0$. We show by induction that $g$ has infinitely many zeros $t_1<t_2<\dots$, that it is increasing at $t_n$ for odd $n$ and decreasing for even $n$, that link 1 is fed on $[0,t_1+\D)$, link 2 on $(t_n+\D,t_{n+1}+\D)$ for odd $n$ and link 1 for even $n\ge2$, and that
\[
q_2(t_n)=y_n,\qquad q_1(t_n)=y_n+\nu\delta,\qquad 0\le y_n\le a\D .
\]
The second equation follows from the first because $g(t_n)=0$. For $n=1$ we have $y_1=0$. Put $\varphi(y)=a(y+a\D)/u$. It maps $[0,a\D]$ into itself, since $2a\le u$.

Let $n$ be odd. Link 1 is fed until $t_n+\D$. Then $q_1=y_n+\nu\delta+a\D$, and $q_2=0$ since $y_n\le a\D\le\nu\D$. From then on link 2 is fed, and $g$ is zero after the further time $r_n$ with $y_n+\nu\delta+a\D-\nu r_n=ar_n+\nu\delta$. So
\[
r_n=\frac{y_n+a\D}u,\qquad y_{n+1}=ar_n=\varphi(y_n),
\]
and $q_1=y_{n+1}+\nu\delta>0$ up to this time, as used.

Let $n$ be even. Link 2 is fed until $t_n+\D$. Then $q_2=y_n+a\D$, and $q_1=z_n:=\max(0,y_n+\nu\delta-\nu\D)$, where $0\le z_n\le\nu\delta$ since $y_n\le\nu\D$. From then on link 1 is fed, and $g$ is zero after the time $r_n$ with $z_n+ar_n=y_n+a\D-\nu r_n+\nu\delta$. So
\[
r_n=\frac{y_n+a\D+\nu\delta-z_n}u,\qquad y_{n+1}=y_n+a\D-\nu r_n=\varphi(y_n)-\frac{\nu(\nu\delta-z_n)}u .
\]
Here $y_{n+1}\le\varphi(y_n)\le a\D$, and $y_{n+1}\ge(a^2\D-\nu^2\delta)/u\ge0$ by the assumption on $\delta$, so $q_2$ stays positive before $t_{n+1}$, as used. In both cases $r_n>0$, so $t_{n+1}=t_n+\D+r_n>t_n+\D$, and $g$ has no other zero in $(t_n,t_{n+1})$, because it is strictly monotone before and after $t_n+\D$. This completes the induction.

The fixed point of $\varphi$ is $y^*=a^2\D/\nu$. Since $|y_{n+1}-\varphi(y_n)|\le\nu^2\delta/u$ and $\varphi$ has slope $a/u=1-\nu/u$, we get $\limsup_n|y_n-y^*|\le\nu\delta$. The length $h_n=t_{n+1}-t_n=\D+r_n$ of the holding that starts at $t_n+\D$ therefore satisfies
\[
\limsup_{n\to\infty}\,\Bigl|h_n-\frac{u\D}\nu\Bigr|\ \le\ \frac{\nu\delta+\nu\delta}u=\frac{2\nu\delta}u ,
\]
because $\D+(y^*+a\D)/u=u\D/\nu$. In this holding the fed link starts with the queue $z_n$ (and $z_n=0$ for link 2), so the mean waiting time of its particles is $z_n/\nu+ah_n/(2\nu)$, where $0\le z_n/\nu\le\delta$. The free-flow time is $\tau$ on link 1 and $\tau+\delta$ on link 2. So in both cases the mean travel time over the holding lies between $\tau+ah_n/(2\nu)$ and $\tau+\delta+ah_n/(2\nu)$. The first holding and the one that contains $T$ have bounded length. Hence the lower and the upper limit of $m_T-\tau-au\D/(2\nu^2)$ lie between $-a\delta/u$ and $\delta+a\delta/u$, and $a/u\le1/2$.
\end{proof}

\section{Formal and numerical checks}

\paragraph{Lean.}
Arithmetic steps of the proofs are formalized in Lean~4 (v4.36.0-rc1) with Mathlib (revision \texttt{d875a8d}), in the folder \texttt{laif/delayed-reactive-routing/lean} of \url{https://github.com/ssenge/LAIF}. The theorems use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. They are statements about real numbers and functions that satisfy the stated relations; the flow model itself is not formalized, and none of the theorems of this paper is formalized as a whole. The following steps are covered.
\begin{itemize}
\item Lemma~\ref{lem:hold}: \texttt{holding\_keeps\_min} is the comparison of the queue times on $[s,s+\D]$, given the formulas for the unfed edges and the lower bound for the fed edge.
\item Lemma~\ref{lem:expiry}: \texttt{expiry\_step\_bounds} gives~\eqref{eq:gain} with $0$ in place of the gain on the left side, that is, $\max(s,E_d)\le E_c\le\max(s,E_d)+F\D/\nu_c$. The theorems \texttt{expiry\_old\_le}, \texttt{expiry\_new\_le} and \texttt{value\_le} are the two cases of the induction step and the passage to queue times, in units with $\D=1$.
\item Proposition~\ref{prop:split}(a): \texttt{queue\_le\_of\_expiry} and \texttt{queue\_C\_le} are the bounds $F\D$ for an unfed and for the fed edge. The theorems \texttt{split\_total\_le} and \texttt{growth\_bound} add them over all $k$ edges and give the weaker total $kF\D$. That one edge is empty, which gives $(k-1)F\D$, is used on paper only.
\item Proposition~\ref{prop:split}(b), any capacities: \texttt{weighted\_deadline} is the use of the rearrangement inequality. For equal capacities \texttt{start\_le}, \texttt{link\_contrib} and \texttt{deadline\_sum} give the count with $k(k-1)\nu\D/2$, which is the third formula for $\lambda$.
\item Proposition~\ref{prop:split}(c) and Theorem~\ref{thm:sp}: \texttt{deficit\_step} is the last inequality in the proof of part~(c). For series-parallel networks as an inductive type, \texttt{SP.cap\_eq} and \texttt{SP.inflow\_le} are~\eqref{eq:cap} and the bound on the inflow of the joining node, and \texttt{SP.deficit\_le} is the induction on the deficits, with the step at a split as a hypothesis.
\item Theorem~\ref{thm:two}: \texttt{orbit\_map\_fixed} is the fixed point $a^2\D/\nu$ of $\varphi$, and \texttt{orbit\_mean\_wait} computes $u(u-\nu)\D/(2\nu^2)$ as the average of $(q_1+q_2)/u$ over the limit cycle.
\item Theorem~\ref{thm:partial}: \texttt{drain\_fits} is the equivalence of $a\D/\nu\le(m-2)\D$ and $u\le(m-1)\nu$, and \texttt{holding\_wait} is the mean waiting time over a holding.
\end{itemize}
Proved on paper only are the existence of the flow, the relations between the dynamics and these steps, the inductions over the changes of the table and over the holdings, Lemmas~\ref{lem:wait}, \ref{lem:dead}, \ref{lem:count} and~\ref{lem:turns}, the values $F$ and $kF/2$ of $\lambda$, and Proposition~\ref{prop:delta}. The Lean folder contains further statements, among them sums over the levels of a hierarchy with the weaker constants $b(b-1)/2$ and $b^2$ per node, which are not used here.

\paragraph{Numerical checks.}
All flows in this paper are piecewise linear, so they can be computed without rounding errors in rational arithmetic. The bounds were compared with such computations in the following cases.
\begin{itemize}
\item For $m$ equal links with $2\le m\le16$ an event-driven computation of the flow gave, for the first $12m-1$ turns, exactly the starting times of the recursion~\eqref{eq:turn} and~\eqref{eq:enew}. For $2\le m\le12$ the total queue at time $60m\D$ was within $1\%$ of the limit in Lemma~\ref{lem:turns}.
\item For $120$ single splits with $2$ to $6$ edges, integer capacities from $1$ to $6$ and inflows that stay below $F$ for a finite time, Lemma~\ref{lem:expiry} and the bound $(k-1)F\D$ held at all breakpoints. The final queue was at least $(\lambda-F/50)\D$.
\item For hierarchies with $(b,h)\in\{(2,1),(2,2),(2,3),(2,4)\}$ and free-flow times $0$, the mean waiting time over the last third of the horizon $90bh\D$ agreed with $h\D$ in double precision. For $(3,2)$ and $(4,2)$ it was $3.24\,\D$ and $4.52\,\D$; the bounds of Theorem~\ref{thm:tree} are $3\D$ and $4\D$, and $4\D$ and $6\D$.
\item For $40$ random series-parallel networks with up to three levels of composition, splits with two or three edges and free-flow times $0$, the late mean waiting time lay within the bounds of Theorem~\ref{thm:sp}, with a tolerance of $\D/20$ on the lower side for the finite horizon.
\item For two equal links and $40$ values of $u$, the first eleven holdings had exactly the lengths~\eqref{eq:rec}, each starting with an empty link. For $60$ pairs $(u,\delta)$ the states $y_n$ and the lengths $h_n$ in the proof of Proposition~\ref{prop:delta} were within $\nu\delta$ and $2\nu\delta/u$ of their limits for $\delta=0$, up to a tolerance of $10^{-6}\D$, for all $n\ge31$ that were computed.
\end{itemize}

\section{Limits and open questions}

The results concern parallel links and series-parallel networks with a constant inflow, and the tables use only the queues of their own edges. The optimum is the free-flow time in all these cases. In networks where the optimum itself has queues, the loss relative to it is not covered.

Some questions are open.
\begin{itemize}
\item What is the exact loss in Theorem~\ref{thm:tree} for $b\ge3$? By Theorem~\ref{thm:links} it is $(b-1)(b+2)\D/(2b)$ for $h=1$. The proof uses the empty start and the constant inflow, which the inner nodes of a deeper tree do not have.
\item What is the loss on $m\ge3$ links for $(m-1)\nu<u<m\nu$? Here a link may not be empty when its turn begins, and turns may be longer than $\D$.
\item What is the exact loss at a split with at least three edges of different capacities, and how large is the loss of tables that add the travel time beyond the next node?
\item How does the loss change for rules that divide the inflow smoothly, or that average the observed travel times over a period, as considered in~\cite{krall}?
\end{itemize}

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}